\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Leb}{\mathcal{L}^1}
\newcommand{\eps}{\varepsilon}
\newcommand{\Jh}{\widehat J}
\newcommand{\Nb}{\overline N}
\newcommand{\nc}{n^{C}}
\newcommand{\nr}{n^{R}}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\wid}{wd}
\newcommand{\zenododoi}{10.5281/zenodo.25565160}
\setlist{itemsep=2pt,topsep=4pt}

\title{Every barrier of the unit square has length at least $2.1$}
\author{Junhui Choi\thanks{Independent researcher. The proof, the certificate, the programs and the text were produced by the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The certificate and the programs are available at \href{https://doi.org/\zenododoi}{doi:\zenododoi}.}}
\date{23 December 2026 \quad (version 2, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={Every barrier of the unit square has length at least 2.1}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
A barrier, or opaque set, of the unit square is a set in the plane that meets every line that meets the square. The paper gives a computer-assisted proof that every barrier has length at least $2.1$, where length means one-dimensional Hausdorff measure. The barrier may be disconnected, it may leave the square, and no regularity is assumed. The largest lower bound found in a literature search on 23 December 2026 was $2.042$ (Kiderlen, December 2026, preprint). The shortest known barrier has length $\sqrt2+\sqrt6/2\approx2.639$. As in Kiderlen's work, projections are changed by shears, and parts of the barrier whose projections change places produce overlap. An inequality that keeps track of the exact lengths of the projections leads to a quadratic inequality for the arclength measure of the barrier. It is combined with covering conditions whose multipliers depend on the position and direction of a second element of the barrier. The bound then follows if a certain function of two elements is bounded below by a positive constant. For a table of $27$ million multipliers this is verified rigorously by two sets of programs that were written separately and use different estimates. The proof, the certificate, the programs and the text were produced by an AI system, Claude Opus 5.6, in a project initiated and directed by the author, who has no mathematical training beyond school level and has not checked the mathematical argument. The result has not been peer reviewed, and it has not been formalized in a proof assistant.
\end{abstract}

\section{Introduction}

Let $Q=[-\frac12,\frac12]^2$. A set $B\subset\R^2$ is called a \emph{barrier} or an \emph{opaque set} of $Q$ if every line that meets $Q$ also meets $B$. A barrier need not be connected, and parts of it may lie outside $Q$. The \emph{length} $|B|$ of $B$ is its one-dimensional Hausdorff outer measure, so it is defined for every set. How short can a barrier be? According to~\cite{KMOP} the notion goes back at least to work of Mazurkiewicz from 1916. The shortest known barrier consists of the shortest tree that connects three corners of $Q$ and half of a diagonal (Figure~\ref{fig:intro}, left). Its length is $\sqrt2+\sqrt6/2=2.6389\ldots$. Table~\ref{tab:bounds} lists the lower bounds that are relevant here.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=3.1,line cap=round]
\draw[gray] (0,0) rectangle (1,1);
\draw[very thick] (0.21132,0.21132) -- (0,1) (0.21132,0.21132) -- (0,0) (0.21132,0.21132) -- (1,0) (0.5,0.5) -- (1,1);
\begin{scope}[xshift=2.05cm]
\draw[gray] (-0.05,0) -- (1.85,0);
\draw[very thick] (0.25,0.85) -- (0.62,0.98) node[right] {$b$};
\draw[very thick] (0.85,0.25) -- (1.2,0.42) node[right] {$c$};
\draw[dashed] (0.435,0.915) -- (0.435,0) (1.025,0.335) -- (1.025,0);
\draw[dotted,thick] (0.435,0.915) -- (1.3658,0);
\end{scope}
\end{tikzpicture}
\caption{Left: the shortest known barrier. Right: two parts $b$ and $c$ of a barrier and their projections to a horizontal line (dashed). If the direction of the projection is changed by a shear, the projection of a point moves with a velocity equal to its height. So the projection of $b$ moves faster than that of $c$, and for one direction (dotted) they coincide.}
\label{fig:intro}
\end{figure}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
lower bound & source & barriers & status \\ \midrule
$2$ & Jones 1964 \cite{Jones} & & journal \\
$2.00002$ & Kawamura et al.\ 2019 \cite{KMOP} & rectifiable & journal \\
$2+6.3\cdot10^{-5}$ & Kiderlen, Pausinger 2026 \cite{KP} & rectifiable & journal \\
$2.001472$ & Tanaka, December 2026 \cite{Tanaka} & rectifiable & Lean, registered \\
$2.003012$ & Vu-Le, December 2026 \cite{VuLe} & rectifiable & draft \\
$2.0030201$ & \cite{OS}, December 2026 & rectifiable & draft \\
$2.042$ & Kiderlen, December 2026 \cite{Kid} & arbitrary & preprint, certificate \\
$2.1$ & this paper & arbitrary & certificate \\ \bottomrule
\end{tabular}
\caption{Lower bounds for the length of a barrier of the unit square. ``Rectifiable'' stands for countable unions of curves of finite length or similar classes, ``arbitrary'' for all sets. ``Registered'' means registered with the Palomar registry of Lean proofs. ``Certificate'' means that the proof depends on a computation for which data and a program are available. Dumitrescu and Jiang~\cite{DJ} proved the bound $2+10^{-12}$ for barriers near the square and $2+10^{-5}$ for barriers inside it. The results of other authors were not checked for this paper.}
\label{tab:bounds}
\end{table}

\begin{theorem}\label{thm:main}
Every barrier $B\subset\R^2$ of the unit square satisfies $|B|\ge\dfrac{21}{10}$.
\end{theorem}

\paragraph{Structure of the proof.}
\begin{enumerate}
\item It is enough to consider finite families of segments whose projections cover the projections of $Q$ up to a small error (Section~\ref{sec:red}).
\item In a fixed direction the overlap of the projections is at most the total length of the projections minus the length of the projection of $Q$. We estimate it from below. If two parts of the family have different heights, their projections move against each other when the direction is sheared (Figure~\ref{fig:intro}, right). Proposition~\ref{prop:star} bounds the amount of pairs that change places by the overlap during the motion. This gives an inequality $\Psi(\nu)\le0$ for the arclength measure $\nu$ of the family, where $\Psi$ is a quadratic form and errors that tend to zero are neglected (Sections~\ref{sec:shear}--\ref{sec:avg}).
\item The projections must cover the projection of $Q$ in every direction. These conditions are linear in $\nu$. We multiply them with nonnegative functions of a second element of the family and subtract them. The result is a function $\Phi(b,b')$ of two elements. If $\Phi$ is bounded below by a positive constant, no barrier is shorter than $2.1$ (Section~\ref{sec:cover}).
\item The multipliers are given by a table (Section~\ref{sec:cert}). For the lower bound of $\Phi$ the directions are reduced to finitely many (Section~\ref{sec:dir}), and the positions are divided into boxes (Section~\ref{sec:pos}). The remaining inequalities are checked by programs (Section~\ref{sec:comp}).
\end{enumerate}
Section~\ref{sec:prior} describes the relation to earlier work, and Section~\ref{sec:ai} the use of AI.

\section{Reduction to finite families of segments}\label{sec:red}

A \emph{family} $F$ is a finite collection of closed segments of positive length, in which segments may be repeated. $|F|$ is the sum of the lengths, and $\bigcup F$ is the union of the segments. Let $\pi_\theta(x,y)=x\cos\theta+y\sin\theta$, and let $\Leb$ be Lebesgue measure on the line. The \emph{deficit} of $F$ is
\[
d(F)=\sup_\theta\,\Leb\bigl(\pi_\theta(Q)\setminus\pi_\theta(\textstyle\bigcup F)\bigr).
\]

\begin{lemma}[Kiderlen {\cite[Lemma 2]{Kid}}]\label{lem:red}
Let $B$ be a barrier of $Q$ with $|B|<\infty$. For every $\eps>0$ there is a family $F$ with $|F|\le|B|+\eps$ and $d(F)\le\eps$.
\end{lemma}

\begin{proof}
We repeat the proof from~\cite{Kid}. There is a Borel set $B'\supset B$ with $|B'|=|B|$, and $B'$ is also a barrier. Write $B'=S\cup S'$ with disjoint Borel sets, where $S$ is countably $1$-rectifiable and $S'$ is purely $1$-unrectifiable \cite[Theorem 15.6]{Mattila}. By the projection theorem of Besicovitch and Federer \cite[Theorem 18.1]{Mattila}, $\Leb(\pi_\theta(S'))=0$ for almost every $\theta$. Hence $\Leb(\pi_\theta(Q)\setminus\pi_\theta(S))=0$ for almost every $\theta$. Up to a null set, whose projections are null sets, $S$ is covered by countably many injective compact $C^1$ arcs $\Gamma_1,\Gamma_2,\dots$ \cite[3.2.29]{Federer}. Assign each point of $S$ to the first arc that contains it. In the arclength parameters of the arcs, the assigned sets have total measure at most $|B|$. Cover them by countably many closed parameter intervals of total length at most $|B|+\eps$, and keep only finitely many of these intervals, so that the others have total length less than $\eps/2$. The omitted arcs contribute less than $\eps/2$ to the projection in every direction. Replace each of the remaining arcs by an inscribed polygon with the same end points. This does not increase the length. The projection of an arc and that of its polygon are intervals, and if the polygons are fine enough, the end points of the two intervals differ by as little as we like, uniformly in $\theta$. So this step costs at most $\eps/2$ in every direction. Let $F$ consist of the edges of the polygons. Then $|F|\le|B|+\eps$ and $\Leb(\pi_\theta(Q)\setminus\pi_\theta(\bigcup F))\le\eps$ for almost every $\theta$. For a finite family the left-hand side is a continuous function of $\theta$, so the inequality holds for every $\theta$.
\end{proof}

\begin{corollary}\label{cor:red}
Let $m>0$. If there is an $\eps_0>0$ such that $d(F)\ge\eps_0$ for every family $F$ with $|F|=m$, then $|B|\ge m$ for every barrier $B$ of $Q$.
\end{corollary}

\begin{proof}
Suppose that $|B|<m$, take $0<\eps<\min(\eps_0,m-|B|)$ and the family $F$ of Lemma~\ref{lem:red}, and add a segment of length $m-|F|>0$. The deficit does not increase, so there is a family of length $m$ with deficit less than $\eps_0$.
\end{proof}

\section{Sheared projections}\label{sec:shear}

We use four coordinate systems $(u_i,v_i)$:
\[
(u_1,v_1)=(x,y),\quad(u_2,v_2)=(y,x),\quad(u_3,v_3)=(x+y,\,y-x),\quad(u_4,v_4)=(y-x,\,x+y).
\]
For a point $z$ we call $v_i(z)$ its \emph{height}. Let $\sigma\in\{1,-1\}$ and $0\le k\le1$, and put
\[
p_k(z)=\sigma u_i(z)+k\,v_i(z).
\]
For a tangent vector $\tau$ write $\tau_u=u_i(\tau)$, $\tau_v=v_i(\tau)$ and $a_k(\tau)=|\sigma\tau_u+k\tau_v|$. We call $a_k(\tau)$ the \emph{amplitude} of $\tau$. The indices $i,\sigma$ are omitted when they are fixed. The set $p_k(Q)$ is an interval of length
\[
\ell_i(k)=1+k\quad(i=1,2),\qquad \ell_i(k)=2\quad(i=3,4).
\]
Let $F$ be a family. The arclength measures of its segments add up to a measure $\nu=\nu_F$ of total mass $|F|$ on the set of all pairs $b=(z,\tau)$, where $z$ is a point and $\tau$ a unit vector; $\tau$ and $-\tau$ are identified. Such a pair is called an \emph{element}. Let $n_k(p)$ be the number of segments of $F$, counted with repetitions, that meet the line $\{p_k=p\}$. This number is finite, and $\int\chi(p)\,n_k(p)\,dp=\int\chi(p_k(z))\,a_k(\tau)\,d\nu$ for every Borel function $\chi\ge0$. We may cut the segments of $F$ into finitely many pieces; this does not change $\nu$, and it changes $n_k$ only at finitely many points. Put
\[
E(k)=\int_\R(n_k-1)^+dp,\qquad e(k)=\int a_k\,d\nu-\ell_i(k).
\]
The number $E(k)\ge0$ measures the overlap. The map $p_k$ is a scalar product with a vector of length at most $2$, so $\Leb\{p\in p_k(Q):n_k(p)=0\}\le2\,d(F)$, and
\begin{equation}\label{eq:excess}
0\le E(k)=\int n_k\,dp-\Leb\{n_k\ge1\}\le e(k)+2\,d(F).
\end{equation}
The function $e$ is convex on $[0,1]$, since $a_k(\tau)$ is convex in $k$ and $\ell_i$ is affine.

\section{A star inequality for one direction}\label{sec:one}

In this section $i,\sigma$ and $k$ are fixed. Let $C$ (the \emph{centre}) and $R$ (the \emph{leaves}) be disjoint subfamilies of $F$, after cutting if necessary, and let $\nc$, $\nr$ be the numbers of their segments that meet $\{p_k=p\}$. Almost everywhere these are integers with $\nc+\nr\le n_k$. Put
\[
J(p)=\int_{-\infty}^p\nc,\qquad \Jh(p)=\min_{z\le p}\bigl(J(z)+p-z\bigr),\qquad Y=J-\Jh\ge0 .
\]
The function $\Jh$ is obtained if the projected mass of $C$ is pushed to the right until its density is at most one. This is the packing of Kiderlen \cite[Section~4.1]{Kid}. The number $Y(p)$ is the length of a queue with arrival rate $\nc$ and service rate $1$. Let $\Pi$ be the set of all $p$ with $\nc(p)\ge1$ or $Y(p)>0$. Almost everywhere
\begin{equation}\label{eq:queue}
\Jh'=\one_\Pi,\qquad Y'=\nc-\one_\Pi .
\end{equation}
Indeed, $Y'=\nc-1$ where $Y>0$. Almost everywhere on $\{Y=0\}$ we have $Y'=0$ and $\nc\le1$, that is, $\nc=\one_\Pi$ because $\nc$ is an integer.

Parts (i) and (ii) of the following lemma are close to~\cite{Kid}; see Section~\ref{sec:prior}.

\begin{lemma}\label{lem:one}
\textup{(i)} $\int_\Pi\nr\,dp\le E(k)$. \quad \textup{(ii)} $0\le Y\le E(k)$. \quad \textup{(iii)} $\int\nr\,Y\,dp\le\frac12E(k)^2$.
\end{lemma}

\begin{proof}
Let $Z(p)=\int_{-\infty}^p(n_k-1)^+$. Then $Z(\infty)=E(k)$. Since $n_k\ge\nc+\nr$, we have $Z'\ge\nc-1+\nr$ where $\nc\ge1$, and $Z'\ge(\nr-1)^+$ where $\nc=0$.

(ii) By \eqref{eq:queue}, $Y'\le(\nc-1)^+\le Z'$, and both functions vanish near $-\infty$. So $0\le Y\le Z\le E(k)$.

(i) From $0\le Y(\infty)=\int(\nc-\one_\Pi)$ we get $\Leb\{\nc=0,\,Y>0\}\le\int_{\nc\ge1}(\nc-1)$. Since $\nr\le1+(\nr-1)^+$,
\begin{align*}
\int_\Pi\nr&\le\int_{\nc\ge1}\nr+\Leb\{\nc=0,Y>0\}+\int_{\nc=0}(\nr-1)^+\\
&\le\int_{\nc\ge1}(\nc-1+\nr)+\int_{\nc=0}(\nr-1)^+\le\int Z'=E(k).
\end{align*}

(iii) We show $\frac12(Z^2-Y^2)'\ge\nr Y$ almost everywhere. If $\nc\ge1$, then $ZZ'-YY'\ge Z(\nc-1+\nr)-Y(\nc-1)\ge Z\nr\ge Y\nr$. If $\nc=0$ and $Y>0$, then $Y'=-1$ and $ZZ'-YY'\ge Z(\nr-1)^++Y\ge Y\nr$. If $\nc=0$ and $Y=0$, then $Y'=0$ and $ZZ'\ge0=\nr Y$. Integration gives $\int\nr Y\le\frac12\bigl(E(k)^2-Y(\infty)^2\bigr)$.
\end{proof}

\section{A star inequality for moving directions}\label{sec:move}

Now $i$ and $\sigma$ are fixed, and $k$ varies. Let $c_0>0$, $t_0>0$, $r>-c_0$ and $0<\kappa\le1$. Let $C$ and $R$ be disjoint subfamilies of $F$, after cutting, such that the heights of all points of $C$ lie in $[-c_0,r]$ and the heights of all points of $R$ are at least $r$. A segment that lies entirely at height $r$ is not allowed in $C$. Every segment $s$ of $C$ and $R$ has a \emph{starting time} $k_s\ge0$. We assume that either $k_s=0$, or $a_{k_s}(s)=0$ and $a_k(s)$ is increasing for $k\ge k_s$; here $a_k(s)$ is the amplitude of the tangent of $s$. At time $k$ only the segments with $k_s\le k$ are used. They form the families $C_k$ and $R_k$. Let $N$ be the sum of $|s|\,|\tau_v|$ over all segments $s$ of $C$ and $R$ whose amplitude decreases somewhere on $[k_s,\kappa]$. We use the weight
\[
g(t)=\frac1{\max(t,t_0)+c_0},\qquad g_0=g(t_0)=\frac1{t_0+c_0}.
\]
If $b$ and $c$ are points with $v(b)>v(c)$, then $p_k(b)-p_k(c)$ is a strictly increasing affine function of $k$. Let $k^*(b,c)\in\R$ be its zero.

\begin{proposition}\label{prop:star}
Let $k_b$ and $k_c$ be the starting times of the segments that contain $b$ and $c$. Then
\begin{multline*}
\int_R\int_C\one\bigl[\max(k_b,k_c)\le k^*\le\kappa\bigr]\,g(v(b))\,a_{k^*}(b)\,a_{k^*}(c)\,ds_c\,ds_b\\
\le\int_0^\kappa E(k)\,dk+g_0\Bigl[\frac12E(\kappa)^2+N\int_0^\kappa E(k)\,dk\Bigr],
\end{multline*}
where $k^*=k^*(b,c)$, and $a_k(b)$ is the amplitude of the segment of $b$. (The pairs with $v(b)=v(c)$ form a null set and are omitted.)
\end{proposition}

\begin{proof}
Let $J_k,\Jh_k,Y_k,\Pi_k$ be the objects of Section~\ref{sec:one} for the families $C_k$ and $R_k$. Fix a point $b$ of $R$ that is not an end point of a segment of $C$, and put $J(k)=J_k(p_k(b))$, $\Jh(k)=\Jh_k(p_k(b))$ and $Y(k)=Y_k(p_k(b))$.

\emph{Structure in $k$.} For two different points $q,q'$ the function $p_k(q)-p_k(q')$ is affine in $k$ and does not vanish identically, so it has at most one zero. We apply this to all pairs of points among $b$ and the end points of the segments of $C$. We remove these zeros and the starting times, that is, finitely many values of $k$. Between them, the order of the projected points and the family $C_k$ do not change, and the multiplicity of $C_k$, that is, the number of its segments that meet $\{p_k=p\}$, is a constant integer between neighbouring projected points. So the value of $J_k$ at each projected point is an affine function of $k$. The function $z\mapsto J_k(z)-z$ is piecewise affine with slopes in $\{-1,0,1,\dots\}$, and its minimum on $(-\infty,p_k(b)]$ is attained at $p_k(b)$ or at the projection of an end point. After removing finitely many further values of $k$ we may assume that on each remaining interval the leftmost minimum point is the projection of the same point. The functions $J(k)$, $\Jh(k)$ and $Y(k)$ are piecewise affine. They are continuous, because a segment has amplitude $0$ when it starts at a time $k_s>0$.

\emph{Crossing mass.} Let $X(k)=\int_C\one[k_c\le k^*(b,c)\le k]\,a_{k^*}(c)\,ds_c$. If the line through a segment $s$ of $C$ contains $b$, then $k^*$ is constant on $s$ and the amplitude vanishes at this time, so $s$ does not contribute. On every other segment $k^*(b,c)$ is a strictly monotone fractional linear function of the arclength. Therefore $X$ is absolutely continuous. A point $c$ is to the left of $b$ in the projection $p_k$ if and only if $k>k^*(b,c)$. Let $\lambda_s(k)$ be the length of the part of $s$ that is to the left of $b$, and let $\delta_s(k)=\partial_ka_k(s)$. Then $J(k)=\sum_{s\in C_k}a_k(s)\lambda_s(k)$, hence
\[
J'(k)=X'(k)+\sum_{s\in C_k}\delta_s(k)\lambda_s(k),\qquad \delta_s(k)\ge-|\tau_v(s)|\,\one[a_k(s)\text{ is decreasing}].
\]

\emph{Case A: the leftmost minimum point is $p_k(b)$.} The slope to the left of $p_k(b)$ is negative, so the multiplicity of $C_k$ is $0$ there. No projected end point coincides with $p_k(b)$, so no segment of $C_k$ covers it. Therefore $X'(k)=0$. On the whole interval of $k$ we have $Y=0$, so $Y'(k)=0$.

\emph{Case B: the leftmost minimum point is $p_k(q)<p_k(b)$ with an end point $q$.} The multiplicity of $C_k$ is $0$ immediately to the left of $p_k(q)$ and at least $1$ immediately to the right of it. So every segment of $C_k$ projects entirely to the left or entirely to the right of $p_k(q)$; we say that it is left or right of $q$. From $\Jh(k)=J_k(p_k(q))+p_k(b)-p_k(q)$ we get $\Jh'(k)=\sum_{s\text{ left of }q}\delta_s|s|+v(b)-v(q)$. Segments left of $q$ are also left of $b$. Since $v(q)\ge-c_0$,
\[
X'=\Jh'+Y'-\sum_{s\in C_k}\delta_s\lambda_s=Y'+v(b)-v(q)-\sum_{s\text{ right of }q}\delta_s\lambda_s\le Y'+v(b)+c_0+N_C ,
\]
where $N=N_C+N_R$ is the decomposition of $N$ into the contributions of $C$ and $R$. Moreover, $p_k(b)\in\Pi_k$, unless $Y(k)=0$ and the multiplicity of $C_k$ at $p_k(b)$ is $0$. In this case $p_k(b)$ is a minimum point too, and it is the right end point of a component of $\{Y_k>0\}$. For each $k$ there are only finitely many points of this kind, so by Fubini's theorem they form a null set of pairs $(b,k)$ for the measure $a_k(b)\,ds_b\,dk$.

Since $0<g(v(b))\le1/(v(b)+c_0)$, we have in both cases, for almost all $(b,k)$,
\begin{equation}\label{eq:pointwise}
g(v(b))\,X'(k)\le\one_{\Pi_k}(p_k(b))+g(v(b))\,Y'(k)+g(v(b))\,N_C\,\one_{\Pi_k}(p_k(b)).
\end{equation}

\emph{Integration.} Multiply \eqref{eq:pointwise} by $a_k(b)$ and integrate over $k_b\le k\le\kappa$ and over $b\in R$. The left-hand side becomes the left-hand side of the proposition. The first term on the right gives $\int_0^\kappa\int_{\Pi_k}n^{R_k}\,dp\,dk\le\int_0^\kappa E$ by Lemma~\ref{lem:one}(i). In the same way the third term gives at most $g_0N_C\int_0^\kappa E$. For the second term we integrate by parts. Since $a_{k_b}(b)Y(k_b)\ge0$,
\[
\int_{k_b}^\kappa a_k(b)\,Y'(k)\,dk\le a_\kappa(b)\,Y(\kappa)+\int_{k_b}^\kappa|\tau_v(b)|\,\one[a_k(b)\text{ is decreasing}]\,Y(k)\,dk .
\]
The right-hand side is nonnegative, so we may replace $g(v(b))$ by $g_0$. The integral over $b$ is at most $g_0\int n^{R_\kappa}Y_\kappa\,dp+g_0N_R\int_0^\kappa E\le g_0\bigl[\frac12E(\kappa)^2+N_R\int_0^\kappa E\bigr]$ by Lemma~\ref{lem:one}(iii) and (ii).
\end{proof}

\section{Averaging}\label{sec:avg}

Cut all segments of $F$ at the lines $|x|=1$ and $|y|=1$. An element $b=(z,\tau)$ with $z=(x,y)$ is called \emph{idle} if $\max(|x|,|y|)>1$, and \emph{active} otherwise. Idle parts of $F$ are not used in any star, but they contribute to $n_k$ and hence to $E(k)$.

For each $i$ we fix constants $0<k_1<k_2\le1$, $s_0>0$, $0<\tau_0\le k_2$, $t_0>0$ and $c_0>s_0$. The values are given in Section~\ref{sec:cert}; they depend only on the type of the coordinate system ($i=1,2$ or $i=3,4$). The starting time of a segment with the tangent $\tau$ is determined by the following rule.
\begin{itemize}
\item If $\sigma\tau_u\tau_v\ge0$, then $k_s=0$. The amplitude does not decrease.
\item If $\sigma\tau_u\tau_v<0$ and $|\tau_u|\ge\tau_0|\tau_v|$, then $k_s=0$. The amplitude decreases at first.
\item If $\sigma\tau_u\tau_v<0$ and $|\tau_u|<\tau_0|\tau_v|$, then $k_s=|\tau_u|/|\tau_v|$. At this time the amplitude is $0$, and it increases afterwards.
\end{itemize}
Note that $a_k(\tau)=\bigl||\tau_u|-k|\tau_v|\bigr|$ if $\sigma\tau_u\tau_v<0$. Let $\alpha_k(\tau)=a_k(\tau)$ for $k\ge k_s$ and $\alpha_k(\tau)=0$ for $k<k_s$. Let
\[
N_{i\sigma}(b)=\begin{cases}|\tau_v|&\text{if $b$ is active, $\sigma\tau_u\tau_v<0$ and $|\tau_u|\ge\tau_0|\tau_v|$,}\\0&\text{otherwise,}\end{cases}\qquad N_{i\sigma}=\int N_{i\sigma}(b)\,d\nu(b).
\]
Finally let
\[
\psi(v)=\min\Bigl(1,\frac{(v+s_0)^+}{2s_0}\Bigr),\qquad
w(k)=\begin{cases}1&k\le k_1\\(k_2-k)/(k_2-k_1)&k_1\le k\le k_2\\0&k\ge k_2 .\end{cases}
\]

\paragraph{The kernels $K_i$.} Let $b=(z,\tau)$ and $b'=(z',\tau')$ be active elements with different heights $v(z)\ne v(z')$. Let $v^+>v^-$ be these heights, and put
\begin{equation}\label{eq:time}
k=-\frac{u(z)-u(z')}{v(z)-v(z')},\qquad\sigma=\sgn k .
\end{equation}
Then $|k|$ is the time at which the projections of $z$ and $z'$ under $p_{|k|}=\sigma u+|k|v$ coincide. Define
\begin{multline}\label{eq:K}
K_i(b,b')=w(|k|)\,\alpha_{|k|}(\tau)\,\alpha_{|k|}(\tau')\,\bigl(\psi(v^+)-\psi(v^-)\bigr)\\
\cdot\tfrac12\bigl[g(v^+)\one(v^-\ge-c_0)+g(-v^-)\one(v^+\le c_0)\bigr],
\end{multline}
where $\alpha$ belongs to the sign $\sigma$. If the heights are equal or if one of the elements is idle, let $K_i(b,b')=0$. For $k=0$ either sign may be chosen, and the choice does not affect integrals with respect to $\nu\otimes\nu$. To see this, let $s$ and $s'$ be two segments. If neither of them lies on a line $u=\mathrm{const}$, or if only one of them does, the pairs of points with $u(z)=u(z')$ form a null set. The same is true if they lie on two different lines $u=\mathrm{const}$. If they lie on the same line, then $\tau_u=\tau'_u=0$, and $\alpha_0=0$ for both signs.

\paragraph{Averages.} For $-s_0\le r\le s_0$ let $R$ consist of the parts of the active segments with heights at least $r$, and let $C$ consist of the parts with heights in $[-c_0,r]$, except for segments at height $r$. The starting rule satisfies the assumptions of Section~\ref{sec:move}, and $N\le N_{i\sigma}$. We take the average of Proposition~\ref{prop:star} over $r\in[-s_0,s_0]$ and $\kappa\in[k_1,k_2]$ with respect to the uniform distributions. A pair of points with heights $v^+>v^-$ is used for a given $r$ if and only if $v^-\le r\le v^+$ and $v^-\ge-c_0$ (up to finitely many $r$). The first condition has the probability $\psi(v^+)-\psi(v^-)$. The probability of $|k|\le\kappa$ is $w(|k|)$, and for the same reason the average of $\int_0^\kappa E$ is $\int_0^{k_2}wE\,dk$. The upper point is always the leaf, so every pair is counted once and not twice.

The same inequality holds for the reflected family $-F$. Here the lower point is the leaf. The functions $a_k$, $E(k)$, $N_{i\sigma}$, the starting rule, and the times and signs in \eqref{eq:time} do not change. The weight becomes $g(-v^-)$, the condition for the centre becomes $v^+\le c_0$, and the probability is the same because $\psi(-v)=1-\psi(v)$. Take the mean of the two inequalities and add over $\sigma=\pm1$. Then
\begin{equation}\label{eq:averaged}
\frac12\iint K_i\,d\nu\,d\nu\le\sum_{\sigma}\Bigl\{\int_0^{k_2}\!w\,E\,dk+g_0\Bigl[\frac12\operatorname*{avg}_{\kappa\in[k_1,k_2]}E(\kappa)^2+N_{i\sigma}\int_0^{k_2}\!w\,E\,dk\Bigr]\Bigr\},
\end{equation}
where $E$ depends on $i$ and $\sigma$. The factor $\frac12$ appears because the double integral counts every pair twice.

\paragraph{The quadratic form.} Let $W_1,\dots,W_4>0$ be weights and let $m>0$. For tangent vectors $t$ of any length define
\begin{equation}\label{eq:fe}
f_{i\sigma}(t)=\int_0^{k_2}w(k)\,a_k(t)\,dk-\frac{\bar c_i|t|}m,\qquad
e^j_{i\sigma}(t)=a_{k_j}(t)-\frac{\ell_i(k_j)|t|}m\quad(j=1,2),
\end{equation}
where $\bar c_i=\int_0^{k_2}w\,\ell_i\,dk$, and let
\begin{multline}\label{eq:P}
P(b,b')=\sum_{i=1}^4W_i\Bigl\{\tfrac12K_i(b,b')-\frac1{2m}\sum_\sigma\bigl[f_{i\sigma}(t)|t'|+|t|f_{i\sigma}(t')\bigr]\\
-g_{0,i}\sum_\sigma\Bigl(\tfrac16\bigl[e^1e^{1\prime}+\tfrac12(e^1e^{2\prime}+e^2e^{1\prime})+e^2e^{2\prime}\bigr]+\tfrac12\bigl[N_{i\sigma}(b)f_{i\sigma}(t')+f_{i\sigma}(t)N_{i\sigma}(b')\bigr]\Bigr)\Bigr\}
\end{multline}
with $e^j=e^j_{i\sigma}(t)$ and $e^{j\prime}=e^j_{i\sigma}(t')$, where $t,t'$ are the tangents of $b,b'$. This is a symmetric function of $b$ and $b'$. Apart from $K_i$ it depends on the positions only through the question whether $b$ and $b'$ are active.

\begin{proposition}\label{prop:quad}
There is a constant $c(m)$, which depends only on $m$ and the fixed constants, such that every family $F$ with $|F|=m$ satisfies
\[
\Psi(\nu):=\iint P(b,b')\,d\nu(b)\,d\nu(b')\le c(m)\,d(F).
\]
\end{proposition}

\begin{proof}
Let $\eps=2d(F)$. Since $\nu$ has the total mass $m$, we have $e_j:=\int e^j_{i\sigma}\,d\nu=e(k_j)$ and $\int f_{i\sigma}\,d\nu=\int_0^{k_2}w(k)\,e(k)\,dk$. By \eqref{eq:excess}, $\int wE\,dk\le\int f_{i\sigma}\,d\nu+\eps\int w\,dk$. For $\kappa=(1-\lambda)k_1+\lambda k_2$ convexity gives $0\le E(\kappa)\le(1-\lambda)A_1+\lambda A_2$ with $A_j=e_j+\eps$. The right-hand side is nonnegative, so we may square the inequality and integrate over $\lambda$. The average of $E(\kappa)^2$ is at most $\frac13(A_1^2+A_1A_2+A_2^2)=\frac13(e_1^2+e_1e_2+e_2^2)+\eps(e_1+e_2)+\eps^2$. We insert these bounds into \eqref{eq:averaged}, multiply by $W_i$ and add. The terms without $\eps$ give $\Psi(\nu)$, and
\[
\Psi(\nu)\le\eps\sum_{i,\sigma}W_i\Bigl\{\int w\,dk+g_{0,i}\Bigl[\frac{e_1+e_2}2+\frac\eps2+N_{i\sigma}\int w\,dk\Bigr]\Bigr\}.
\]
Since $a_k\le2$, $e_j\le2m$, $N_{i\sigma}\le\sqrt2\,m$ and $\eps\le2\sqrt2$, the sum is bounded by a constant.
\end{proof}

\section{Covering conditions and certificates}\label{sec:cover}

Let $q(z)=x+ky$ or $q(z)=y+kx$ with $|k|\le1$. Then $q(Q)=[-w_q,w_q]$ with $w_q=(1+|k|)/2$. We call $q$ a \emph{shear} and this interval its \emph{window}. Let $\chi\ge0$ be a bounded Borel function on $\R$ with $\int_{-w_q}^{w_q}\chi=1$. If $n(p)$ is the number of segments of $F$ that meet $\{q=p\}$, then
\begin{equation}\label{eq:cover}
\int\chi(q(z))\,|q(\tau)|\,d\nu=\int_\R\chi\,n\,dp\ge\int_{-w_q}^{w_q}\chi\,\one[n\ge1]\,dp\ge1-2\,\|\chi\|_\infty\,d(F).
\end{equation}
For $d(F)=0$ this is inequality (4) of~\cite{Kid}. Values of $\chi$ outside the window only make the left-hand side larger.

\begin{proposition}\label{prop:cert}
Let $m>0$. Let $(q_l,\chi_l)$ be finitely many pairs as above, and let $U_l\ge0$ be bounded Borel functions of an element. Put $A_l(b)=\chi_l(q_l(z))\,|q_l(\tau)|$ for $b=(z,\tau)$. Suppose that there is a constant $\eta>0$ with
\begin{equation}\label{eq:Phi}
\Phi(b,b'):=P(b,b')-\frac12\sum_lU_l(b)\Bigl(A_l(b')-\frac{|\tau'|}m\Bigr)-\frac12\sum_lU_l(b')\Bigl(A_l(b)-\frac{|\tau|}m\Bigr)\ge\eta
\end{equation}
for all pairs of elements with unit tangents, except possibly for a set of pairs that is a null set for $\nu_F\otimes\nu_F$ for every family $F$. Then $|B|\ge m$ for every barrier $B$ of $Q$.
\end{proposition}

\begin{proof}
Let $|F|=m$ and $\nu=\nu_F$. By \eqref{eq:cover},
\[
\iint\sum_lU_l(b)\Bigl(A_l(b')-\frac1m\Bigr)d\nu(b)\,d\nu(b')=\int\sum_lU_l(b)\Bigl(\int A_l\,d\nu-1\Bigr)d\nu(b)\ge-c'\,d(F)
\]
with $c'=2m\sup_b\sum_lU_l(b)\|\chi_l\|_\infty$. Hence $\Psi(\nu)\ge\iint\Phi\,d\nu\,d\nu-c'd(F)\ge\eta m^2-c'd(F)$. Together with Proposition~\ref{prop:quad} we get $d(F)\ge\eta m^2/(c(m)+c')$. This is a positive number that does not depend on $F$, and Corollary~\ref{cor:red} applies.
\end{proof}

It is not enough that $\Phi$ is positive for every pair, because the set of positions is unbounded and $P$ is not continuous. The constant $\eta$ is needed.

\begin{remark}
If a family $F$ of length $m$ is a barrier, then $d(F)=0$ and therefore $\iint\Phi\,d\nu\,d\nu\le0$, whatever the multipliers are. So the method cannot prove a false bound: there is no certificate for a number $m$ that is the length of a barrier consisting of finitely many segments.
\end{remark}

\section{The certificate}\label{sec:cert}

From now on $m=21/10$. The constants are as follows.
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
coordinate systems & $c_0$ & $t_0$ & $k_1$ & $k_2$ & $s_0$ & $\tau_0$ & $W_i$ \\ \midrule
$i=1,2$ & $13/20$ & $3/10$ & $2/5$ & $4/5$ & $1/10$ & $3/5$ & $31/100$ \\
$i=3,4$ & $51/50$ & $1/2$ & $1/4$ & $11/20$ & $7/50$ & $2/5$ & $157/100$ \\ \bottomrule
\end{tabular}
\end{center}

\paragraph{Symmetry.} Let $\mathcal G$ be the group of the eight symmetries of $Q$. It acts on elements by $h(z,\tau)=(hz,h\tau)$.

\begin{lemma}\label{lem:sym}
$P(hb,hb')=P(b,b')$ for $h\in\mathcal G$.
\end{lemma}

\begin{proof}
It is enough to consider two reflections that generate $\mathcal G$. The reflection $(x,y)\mapsto(y,x)$ exchanges the coordinate systems $1$ and $2$, and it replaces $(u_3,v_3)$ by $(u_3,-v_3)$ and $(u_4,v_4)$ by $(-u_4,v_4)$. The reflection $(x,y)\mapsto(-x,y)$ replaces $(u_1,v_1)$ by $(-u_1,v_1)$ and $(u_2,v_2)$ by $(u_2,-v_2)$, and it exchanges the systems $3$ and $4$. Systems of the same type have the same constants. A change of the sign of $u$ or of $v$ changes the signs of $k$ and $\sigma$. The quantities $\sigma\tau_u\tau_v$ and $|\sigma\tau_u+|k|\tau_v|$ are then the same as before for the new sign $\sigma$. If the sign of $v$ changes, the two terms in the bracket of \eqref{eq:K} are exchanged, and $\psi(v^+)-\psi(v^-)$ does not change. In \eqref{eq:P} we add over both signs $\sigma$, so $P$ does not change.
\end{proof}

\paragraph{Tests.} We use the $20$ shears $x+\frac j5y$ $(|j|\le5)$ and $y+\frac j5x$ $(|j|\le4)$. For a shear with the parameter $j$ the window is divided into $20+4|j|$ intervals of length $\frac1{20}$. The end points of the intervals are called \emph{knots}. There are $620$ knots for all shears together. For each knot we take the hat function of height $1$ that vanishes at a distance of $\frac1{20}$ or more, divided by its integral over the window. For the two end points of the window only one half of the hat function lies in the window. The values outside do no harm, as was said after \eqref{eq:cover}.

If the multipliers of one shear $q$ are combined, we get a continuous function $V_q(b;\cdot)\ge0$ on $\R$. It vanishes at a distance of $\frac1{20}$ or more from the window, and it is affine between neighbouring knots and also between an end point of the window and the point at the distance $\frac1{20}$ outside of it. The sum of all multipliers is $S(b)=\sum_q\int_{-w_q}^{w_q}V_q(b;p)\,dp$. So we may write
\begin{equation}\label{eq:M}
\sum_lU_l(b)\Bigl(A_l(b')-\frac{|\tau'|}m\Bigr)=\sum_qV_q(b;q(z'))\,|q(\tau')|-\frac{S(b)|\tau'|}m=:M(b,b')
\end{equation}
and
\begin{equation}\label{eq:PhiM}
\Phi(b,b')=P(b,b')-\tfrac12M(b,b')-\tfrac12M(b',b).
\end{equation}

\paragraph{Dependence on the position of $b$.} Let $T=\{(x,y):0\le y\le x\}$. We first define $V_q(b;\cdot)$ for elements $b=(z,\tau)$ with $z\in T$. For $x\le1$ (active elements) the function $V_q$ is a bilinear interpolation in $z$ on each cell of a rectangular grid. The coordinates of the grid are, in units of $\frac1{20}$, the $35$ numbers
\[
0,\tfrac12,1,\tfrac32,\dots,\tfrac{27}2,14,15,16,17,18,19,20 .
\]
For $x>1$ (idle elements) $V_q$ does not depend on $z$. For an arbitrary element $b$ we choose $h\in\mathcal G$ with $hz\in T$ and define $M(b,b')=M(hb,hb')$. This is again of the form \eqref{eq:M}, because $\mathcal G$ permutes the $20$ shears up to sign and the knots are symmetric. If there are several possible $h$, any choice is allowed as long as it is Borel measurable. The verification covers all choices.

\paragraph{Dependence on the direction of $b$.} There are $28$ \emph{base directions}: the directions
\[
(1,0),(5,1),(31,9),(5,2),(7,3),(5,3),(5,4),(1,1),(4,5),(3,5),(3,7),(2,5),(9,31),(1,5)
\]
and the same directions rotated by $90^\circ$. Directions are considered up to sign. The base directions divide the directions into $28$ closed \emph{base sectors}. Among the base directions are all directions $t$ for which one of the following numbers is zero for some $i,\sigma$ and some shear $q$:
\[
q(t),\quad a_{k_1}(t),\quad a_{k_2}(t),\quad t_u,\quad t_v,\quad |t_u|-\tau_0|t_v| .
\]
The number $|t_u|-\tau_0|t_v|$ vanishes for the eight \emph{threshold directions} $(7,3)$, $(5,3)$, $(3,5)$, $(3,7)$, $(-3,7)$, $(-3,5)$, $(-5,3)$, $(-7,3)$, for exactly one $i$ in each case. There the starting rule and $N_{i\sigma}$ are discontinuous. Therefore a threshold direction is represented by two nodes, one for each of the two adjacent base sectors. All other base directions are represented by one node. This gives $36$ \emph{base nodes}. The group $\mathcal G$ permutes the base directions up to sign, the base sectors and the base nodes. A base node $a$ is a vector $D_a$, namely the base direction times a power of two. If $t=\lambda D_a+\lambda'D_{a'}$ with $\lambda,\lambda'\ge0$ lies in the base sector with the nodes $a,a'$, then $V_q$ is the interpolation $V_q(z,t;\cdot)=\lambda V_q(z,D_a;\cdot)+\lambda'V_q(z,D_{a'};\cdot)$. In a threshold direction we take the value of the node that belongs to the side $|t_u|\ge\tau_0|t_v|$. This is the side to which the starting rule assigns this direction. The convention is important, since a segment can have exactly this direction. For example, let $b=((-0.1875,-0.3625),(3,7)/\sqrt{58})$ and $b'=((0,0.55),(-4,3)/5)$. With the convention $\Phi(b,b')$ is about $0.046$, and with the other node it would be about $-0.120$. (The point $(0,0.55)$ lies on an axis, so there are two choices for $h$. These values belong to $h(x,y)=(y,x)$; for the other choice they are about $0.089$ and $-0.077$.)

\paragraph{The table.} The certificate consists of the values of $V_q$ at the $620$ knots for the $35^2+1$ positions (the last one stands for idle elements) and the $36$ base nodes. These are $27\,364\,320$ numbers. They are nonnegative multiples of $2^{-30}$ and at most $1.965$, and $S(b)\le21.05$ at all nodes. They were found by numerical optimization. The proof does not depend on how they were found.

The computational part of the proof is the following statement.

\begin{proposition}\label{prop:comp}
For the certificate described above, $\Phi(b,b')\ge2\cdot10^{-8}$ for all pairs of elements $b=(z,\tau)$, $b'=(z',\tau')$ with unit tangents and $z\ne z'$.
\end{proposition}

The pairs with $z=z'$ form a null set of the kind that is allowed in Proposition~\ref{prop:cert}, since for a given $b$ every segment contains at most one element with the same position. So Theorem~\ref{thm:main} follows from Propositions~\ref{prop:cert} and~\ref{prop:comp}. The next two sections reduce Proposition~\ref{prop:comp} to inequalities that are checked by programs.

\section{Reduction to finitely many directions}\label{sec:dir}

In this section the positions $z,z'$ are fixed. We extend $\Phi$, $P$ and $M$ to tangent vectors $t,t'$ of any length, so that they are positively homogeneous of degree one in $t$ and in $t'$. If a vector lies in a sector with the nodes $d_1,d_2$, we write it as $t=w_1d_1+w_2d_2$ with $w_1,w_2\ge0$; if necessary, $d_2$ is replaced by $-d_2$ and $t$ by $-t$.

Each base sector is divided into one, two or four \emph{fine sectors}. Their nodes are the vectors $(1-\beta)D_a+\beta D_{a'}$ with $\beta\in\{0,\frac14,\frac12,\frac34,1\}$. There are $84$ fine sectors and $92$ \emph{fine nodes} $d_1,\dots,d_{92}$; the $36$ base nodes are among them. The half angle of every fine sector is less than $1.7^\circ$. If $t=w_1d_1+w_2d_2$ lies in a fine sector with half angle $\vartheta$, then
\begin{equation}\label{eq:norm}
\cos\vartheta\,(w_1|d_1|+w_2|d_2|)\le|t|\le w_1|d_1|+w_2|d_2| .
\end{equation}
For the first inequality take the scalar product of $t$ with the unit vector that bisects the sector. For a fine node $i$ let $\zeta_i$ be the smallest of the numbers $\cos\vartheta$ of the fine sectors that have $i$ as a node. In general these are two sectors. A node of a threshold direction belongs to only one fine sector, and $\zeta_i$ is the number $\cos\vartheta$ of this sector.

\subsection{The part without $K$}

Let $P_0$ be the function $P$ without the terms $\frac12W_iK_i$. Consider $P_0(t,t')$ as a function of $t$ in a base sector. The function $t\mapsto\int wa_k(t)\,dk$ is convex, and it appears with the coefficients $-\frac{W_i}{2m}|t'|$ and $-\frac12W_ig_{0,i}N_{i\sigma}(b')$. The functions $a_{k_1}(t)$, $a_{k_2}(t)$ and $N_{i\sigma}(b)$ are linear in $t$. So
\begin{equation}\label{eq:decomp}
P_0(t,t')=\varphi(t)+n(b')\,|t|
\end{equation}
with a function $\varphi$ that is concave and positively homogeneous in the base sector (it also depends on $t'$). We collect the coefficients of $|t|$ in \eqref{eq:P}. With $\ell_j=\ell_i(k_j)$, $A_j=a_{k_j}(t')$ and sums over $i$ and $\sigma$ we get
\begin{gather}
n(b')=\Bigl(\frac{c_*}m-c_{**}\Bigr)|t'|-\frac1{2m}\sum_{i,\sigma}W_i\int_0^{k_2}wa_k(t')\,dk+L(b'),\notag\\
c_*=\frac1m\sum_{i,\sigma}W_i\bar c_i,\qquad c_{**}=\frac1{6m^2}\sum_{i,\sigma}W_ig_{0,i}(\ell_1^2+\ell_1\ell_2+\ell_2^2),\label{eq:n}\\
L(b')=\sum_{i,\sigma}W_ig_{0,i}\Bigl[\frac{\bar c_iN_{i\sigma}(b')}{2m}+\frac{\ell_1(A_1+\frac12A_2)+\ell_2(A_2+\frac12A_1)}{6m}\Bigr]\ge0.\label{eq:L}
\end{gather}
The function $L$ is linear on each base sector. The number $n(b')$ depends on the tangent $t'$ of $b'$ and on the question whether $b'$ is active. For an element with the tangent $d_i$ we write $n(d_i)$, $\Nb(d_i)$ and so on.

\begin{lemma}
$\sum_{i,\sigma}W_i\int_0^{k_2}wa_k(t)\,dk\ge2.3\,|t|$ for all $t$.
\end{lemma}

\begin{proof}
We have $|t_u+kt_v|+|t_u-kt_v|\ge2|t_u|$ and $\int_0^{k_2}w\,dk=\frac12(k_1+k_2)$, which is $\frac35$ for $i=1,2$ and $\frac25$ for $i=3,4$. So for $t=(x,y)$ the sum is at least
\[
2\cdot0.31\cdot\tfrac35(|x|+|y|)+2\cdot1.57\cdot\tfrac25(|x+y|+|x-y|)=0.372(|x|+|y|)+2.512\max(|x|,|y|).
\]
By symmetry let $t=(\cos\xi,\sin\xi)$ with $0\le\xi\le45^\circ$. The right-hand side is a concave function of $\xi$ with the values $2.884$ and $3.256/\sqrt2>2.302$ at the ends.
\end{proof}

Therefore $n(b')\le\Nb(b'):=\beta_*|t'|+L(b')$ with $\beta_*=c_*/m-c_{**}-2.3/(2m)=-1.4417\ldots<0$. Since $\beta_*<0$ and $L$ is linear on base sectors, $\Nb$ is nonnegative everywhere if it is nonnegative at the base nodes. The function $L$ depends on whether $b'$ is active, because $N_{i\sigma}(b')=0$ for idle elements. At the base nodes $\Nb$ is at least $0.915$ for active elements and at least $0.794$ for idle elements. Consequently the positive part $n(b')^+$ is at most $\Nb(b')$.

Now let $t=\sum w_id_i$ and $t'=\sum w_j'd_j$ lie in fine sectors; the sums have two terms each. By \eqref{eq:norm}, $n(b')|t|\ge\sum_iw_i|d_i|\bigl(n(b')-(1-\zeta_i)n(b')^+\bigr)$. With the concavity of $\varphi$ we get
\[
P_0(t,t')\ge\sum_iw_i\bigl[P_0(d_i,t')-(1-\zeta_i)|d_i|\,\Nb(b')\bigr].
\]
As a function of $t'$ in a base sector, the bracket is again the sum of a concave homogeneous function and a multiple of $|t'|$. The coefficient of $|t'|$ is $n(d_i)-(1-\zeta_i)|d_i|\beta_*$, and its positive part is at most $\Nb(d_i)+(1-\zeta_i)|d_i||\beta_*|$. Repeating the argument we obtain
\begin{equation}\label{eq:Q}
\begin{gathered}
P_0(t,t')\ge\sum_{i,j}w_iw_j'\,Q_{ij},\\
Q_{ij}=P_0(d_i,d_j)-(1-\zeta_i)|d_i|\,\Nb(d_j)-(1-\zeta_j)|d_j|\bigl(\Nb(d_i)+(1-\zeta_i)|d_i||\beta_*|\bigr).
\end{gathered}
\end{equation}
There are three tables $Q$: for two active elements, for an idle and an active element, and for two idle elements. In each case $N_{i\sigma}$ and $\Nb$ are taken for the type of the element in question.

\subsection{The multipliers}

At the fine nodes, $V_q$ and $S$ are obtained from the base nodes by interpolation, and $|q(t')|$ is linear on base sectors. Let $[M(b,b')]_{ij}$ be the values of $M(b,b')$ at base nodes $t=D_a$, $t'=D_{a'}$, interpolated in both variables to the fine nodes $d_i$ and $d_j$. If $d_j=(1-\beta)D_a+\beta D_{a'}$, this replaces $|d_j|$ in the term $-S(b)|t'|/m$ by $\rho_j=(1-\beta)|D_a|+\beta|D_{a'}|$. In $-\frac12M(b,b')$ this term is $+S(b)|t'|/(2m)$. Since $S\ge0$ and $|t'|\ge\sum_jw_j'\zeta_j|d_j|$ by \eqref{eq:norm}, a lower bound contains the factor $\zeta_j|d_j|$. The difference is corrected with the numbers $\gamma_j=(\rho_j-\zeta_j|d_j|)/(2m)\ge0$. Let $S_i(b)$ be the value of $S$ at the node $d_i$ and put
\begin{equation}\label{eq:R}
R_{ij}=Q_{ij}-\gamma_jS_i(b)-\gamma_iS_j(b')-\tfrac12[M(b,b')]_{ij}-\tfrac12[M(b',b)]_{ij}.
\end{equation}
Then $\Phi(b,b')-\sum_r\frac12W_rK_r(b,b')\ge\sum_{i,j}w_iw_j'R_{ij}$ for $t=\sum w_id_i$ and $t'=\sum w_j'd_j$ in fine sectors.

\subsection{The kernels $K_i$}

For two active elements let $K_{ij}=\sum_{r=1}^4\frac12W_rK_r(b,b')$ with the tangents $t=d_i$ and $t'=d_j$. For a double base node the starting rule is applied as in the adjacent sector. In the coordinate system $r$ let $k$ be the number from \eqref{eq:time}. By definition $|\sigma t_u+|k|t_v|=|t_u+kt_v|$. The equation $t_u+kt_v=0$ holds for $t=D:=z-z'$. So in all four coordinate systems the only direction in which $t_u+kt_v$ vanishes is the direction $D$ of the line through $z$ and $z'$. In a base sector, $\alpha_{|k|}(t)$ is either $|t_u+kt_v|$ or $(|k||t_v|-|t_u|)^+$. In both cases it is linear in $t$ on each side of $D$, and it vanishes at $D$ if $D$ lies in this sector.

\begin{lemma}\label{lem:dir}
Let $z\ne z'$ and $D=z-z'$, let $b$ and $b'$ be active, and let $\delta>0$. Suppose that
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item $R_{ij}+K_{ij}\ge\delta$ for all fine nodes $i,j$;
\item if $D$ is a positive or negative multiple of $w_1d_p+w_2d_q$ with $w_1,w_2\ge0$, $w_1+w_2=1$, where $p,q$ are the nodes of a fine sector, then
\[
w_1R_{pj}+w_2R_{qj}\ge\delta\quad\text{and}\quad w_1R_{jp}+w_2R_{jq}\ge\delta\qquad\text{for all fine nodes }j .
\]
\end{enumerate}
Then $\Phi(b,b')\ge0.38\,\delta$ for all unit tangents. If at least one of the elements is idle, the same conclusion holds if $R_{ij}\ge\delta$ for all $i,j$.
\end{lemma}

\begin{proof}
Fix a pair of fine sectors and let $\underline R(t,t')=\sum w_iw_j'R_{ij}$ be the bilinear function with the values $R_{ij}$ at the nodes; let $K(t,t')=\sum_r\frac12W_rK_r$. Then $\Phi\ge\underline R+K$.

If $D$ lies in the interior of neither of the sectors, then $K$ is bilinear, and $\Phi\ge\sum w_iw_j'(R_{ij}+K_{ij})\ge\delta\sum w_i\sum w_j'$.

Suppose that $D$ lies in the interior of the sector of $t$, but not of the sector of $t'$. Normalize $D=w_1d_p+w_2d_q$ with $w_1+w_2=1$. Then $t=\mu D+\lambda d_a$ with $\mu,\lambda\ge0$ and a node $d_a$ of the sector. Since $K(\cdot,t')$ is linear between $D$ and $d_a$ and vanishes at $D$,
\[
\Phi(t,t')\ge\mu\,\underline R(D,t')+\lambda\,(\underline R+K)(d_a,t')\ge\delta(\mu+\lambda)\sum w_j'
\]
by (V2) and (V1). The case with exchanged roles is the same.

If $D$ lies in the interior of both sectors, they are equal, $t=\mu D+\lambda d_a$ and $t'=\mu'D+\lambda'd_{a'}$. Then
\[
\Phi(t,t')\ge\mu\mu'\underline R(D,D)+\mu\lambda'\underline R(D,d_{a'})+\lambda\mu'\underline R(d_a,D)+\lambda\lambda'(\underline R+K)(d_a,d_{a'})\ge\delta(\mu+\lambda)(\mu'+\lambda').
\]
In all cases the last factors are the sums of the coefficients of $t$ and $t'$ with respect to the nodes. The node vectors have length at most $1.61$, so for unit vectors these sums are at least $1/1.61$, and $1/1.61^2>0.38$.

A tangent in a threshold direction belongs, by the convention of Section~\ref{sec:cert}, to the node on the side $|t_u|\ge\tau_0|t_v|$, and $\Phi$ is equal to the value for this sector. For idle elements $K=0$.
\end{proof}

\section{Positions}\label{sec:pos}

From now on positions and heights are given in units of $\frac1{20}$; the formulas of the earlier sections still refer to the original units. Then $Q=[-10,10]^2$, elements with $\max(|x|,|y|)\le20$ are active, the knots are integers, and the coordinates of the grid are multiples of $\frac12$.

\paragraph{Symmetries.} Given two elements, we apply a symmetry that moves the position of the second one to $T$. So we may assume that the positions are $z=hc$ and $z'$ with $c,z'\in T$ and $h\in\mathcal G$. Because of $\Phi(b,b')=\Phi(b',b)$ and Lemma~\ref{lem:sym}, the triples $(c,h,z')$ and $(z',h^{-1},c)$ are equivalent. Six of the eight elements of $\mathcal G$ satisfy $h=h^{-1}$. For these it is enough to consider unordered pairs $\{c,z'\}$. The rotations by $90^\circ$ and $270^\circ$ are inverse to each other. For one of them all ordered pairs are considered, and the other one is omitted. So there are seven cases for two active elements.

If $z$ lies on the boundary of $T$ or on one of its images, there are several choices for $h$ and hence for the multipliers. The set $T$ is closed and all $h$ are considered, so the check covers every choice.

\paragraph{Boxes.} A box is a product of four closed intervals for the coordinates of $c$ and $z'$. The programs compute lower bounds that are valid on the whole box, both for (V1) and for (V2). In (V2) the direction $D$ ranges over all directions of the vectors $z-z'$. These vectors form a rectangle. If it does not contain $0$, the directions form an angle of less than $180^\circ$ whose sides pass through corners of the rectangle, and the expressions in (V2) are linear in $(w_1,w_2)$, so it is enough to consider the ends of the range in each fine sector. If the rectangle contains $0$, all directions are considered. If one of the inequalities cannot be proved, the box is divided in the middle. Any coordinate may be chosen for this. A box is discarded if its rectangle for $c$ or for $z'$ has at most one point in common with $T$. Such a point $(a,a)$ is a limit of interior points of $T$, so it also belongs to other closed boxes, which are checked.

On a closed box we need values of $K_i$ for $k=0$ and at the heights $\pm c_0$. If $k$ does not change its sign on the box, the corresponding sign $\sigma$ is also used where $k=0$. If $k$ changes its sign, only those amplitudes are used that are given by the same formula for both signs. A term of \eqref{eq:K} that contains an indicator function is used only if the indicator is $1$ on the whole box. By the remark after \eqref{eq:K} and since $K_i\ge0$, this gives lower bounds.

The archive contains two sets of programs, which are called \texttt{vertex} and \texttt{meanvalue} after their folders.

\subsection{The program \texttt{vertex}: values at the vertices}

This program evaluates $R_{ij}+K_{ij}$ at the $16$ vertices of the box and subtracts bounds for the error of the interpolation between the vertices.

\begin{lemma}\label{lem:vertex}
Let $f$ be a Lipschitz function on a box with the side lengths $h_1,\dots,h_4$, and suppose that $m_d\le\partial_df\le M_d$ almost everywhere, for $d=1,\dots,4$. Then $f\ge\min f(\text{vertices})-\sum_d\frac{h_d}4(M_d-m_d)$.
\end{lemma}

\begin{proof}
First let $f$ be a function of one variable on $[a,a+h]$, and let $I\!f$ be the affine function with the same values at the ends. At $x=a+\lambda h$ we have $f(x)\ge f(a)+m_1\lambda h$ and $f(x)\ge f(a+h)-M_1(1-\lambda)h$. The combination with the weights $1-\lambda$ and $\lambda$ gives $f(x)\ge I\!f(x)-\lambda(1-\lambda)h(M_1-m_1)\ge I\!f(x)-\frac h4(M_1-m_1)$. For four variables let $I_d$ be this operation in the variable $d$. The function $I_1I_2I_3I_4f$ is at least the minimum over the vertices, and $I_1I_2I_3I_4f-f=\sum_dI_1\cdots I_{d-1}(I_df-f)$. The operators $I_e$ form averages, so the errors add up. (By Fubini's theorem and continuity the bounds for the derivatives can be used on all lines parallel to the axes.)
\end{proof}

\begin{lemma}\label{lem:kink}
Let $q$ be a linear function on a rectangle with the range $[q^-,q^+]$ and $r=q^+-q^-$. Let $V$ be a continuous function on $\R$ that is affine between the integers, and let $\Delta_n$ be the change of its slope at the integer $n$. Let $I$ denote the bilinear interpolation between the vertices of the rectangle. Then
\[
I(-V\circ q)-(-V\circ q)\le\sum_{q^-<n<q^+}(-\Delta_n)^+\min\Bigl(n-q^-,\ q^+-n,\ \frac r4\Bigr).
\]
\end{lemma}

\begin{proof}
On $[q^-,q^+]$ the function $-V$ is the sum of an affine function and of the functions $-\Delta_n(q-n)^+$. If $-\Delta_n\le0$, this function is concave in each coordinate, and its contribution to the left-hand side is at most $0$. Let $\phi=(q-n)^+$. From $0\le\phi\le q^+-n$ we get $I\phi-\phi\le q^+-n$. Since $\phi-(n-q)^+$ is affine, $I\phi-\phi=I(n-q)^+-(n-q)^+\le n-q^-$. The derivatives of $\phi$ in the direction of the coordinate $d$ lie between $0$ and $\partial_dq$, so the proof of Lemma~\ref{lem:vertex} gives $I\phi-\phi\le\frac14\sum_dh_d|\partial_dq|=\frac r4$.
\end{proof}

\emph{Multipliers.} The boxes are contained in products of two cells of the grid. There $V_q(c;p)=\sum_\rho\omega_\rho(c)V_q^\rho(p)$, where $\rho$ runs through the four corners of the cell of $c$ and the weights $\omega_\rho$ are bilinear. The interpolation in $c$ makes no error, since $V_q$ is bilinear in $c$. So for the terms $-\frac12V_q(c;q(h^{-1}z'))|q(D_a)|$ of $-\frac12M(b,b')$ only the interpolation in $z'$ matters, and Lemma~\ref{lem:kink} applies with $\Delta_n=\sum_\rho\omega_\rho(c)\Delta_n^\rho$. We use $(-\Delta_n)^+\le\sum_\rho\max\omega_\rho\cdot(-\Delta_n^\rho)^+$. The term $M(b',b)$ is treated in the same way with exchanged roles. The terms with $S$ are bilinear in the position and make no error in $M$; in $\gamma_jS_i$ and $\gamma_iS_j$ the maximum of $S$ over the vertices is used.

\emph{Kernels.} For each of the four coordinate systems those parts of $K_i$ are kept that can be described by one formula on the whole box. The term is dropped if the difference of the heights vanishes somewhere on the box, and a base node is only used if the starting rule and the sign of $\Lambda_i=t_u+kt_v$, $t=D_i$, are constant for all $k$ that occur in the box. The remaining terms have the form $\pm\mu\,\Lambda_i\Lambda_j$, where $\mu\ge0$ depends only on the positions. The derivative in the direction of a coordinate is $\pm(\mu'\Lambda_i\Lambda_j+\mu k'(t_{v,i}\Lambda_j+\Lambda_it_{v,j}))$. The programs compute intervals for $k$, $\mu'$, $k'$ and $\mu k'$ on the box with interval arithmetic. If $\wid$ denotes the length of an interval and $|\cdot|$ the largest absolute value, the length of the interval for the derivative is at most
\[
\wid(\mu')|\Lambda_i||\Lambda_j|+\bigl(|\mu'|\wid(k)+\wid(\mu k')\bigr)\bigl(|t_{v,i}||\Lambda_j|+|\Lambda_i||t_{v,j}|\bigr)+2|\mu k'|\wid(k)|t_{v,i}||t_{v,j}| .
\]
A quarter of this number times the side length is subtracted according to Lemma~\ref{lem:vertex}.

The sum of multiplier terms and kernels is formed at each vertex before the minimum is taken. So opposite slopes of the two parts can cancel. The bounds are computed for the $36$ base nodes and interpolated to the fine nodes. This is correct for the kernels if $D$ cannot lie in the interior of the base sector. For fine nodes in the interior of a base sector that $D$ may meet, the kernels are computed for the fine node itself.

\emph{Starting boxes.} These are the products of two cells of the grid that meet the interior of $T$; the cells on the diagonal are among them. There are $34\cdot35/2=595$ such cells, and the seven cases give $6\cdot\frac{595\cdot596}2+595^2=1\,417\,885$ starting boxes.

\subsection{The program \texttt{meanvalue}: slopes at the centre}

This program uses the bound
\[
R_{ij}+K_{ij}\ge(\text{value at the centre})-\rho_0-\sum_{d=1}^4\eta_d\bigl(|G_d|+\rho_d\bigr),
\]
where $\eta_d$ is half of the side length, $G_d$ is a slope at the centre, $\rho_d$ is a bound for the variation of the slope on the box, and $\rho_0$ is the sum of the numbers $\rho$ of the next paragraph, multiplied by the factors $\frac12|q(D_a)|$.

For the multipliers let $c^\circ$ be the centre of the box for $c$ and $W(p)=V_q(c^\circ;p)$. Let $[p^\circ-r,p^\circ+r]$ be the range of $p=q(h^{-1}z')$. For any number $s$, the smallest $\rho\ge0$ with $W(p)\le W(p^\circ)+s(p-p^\circ)+\rho$ on this range is found by looking at the two ends of the range and at the knots, because the difference of the two sides is affine between the knots. The program chooses $s$ close to the slope of $W$. The dependence on $c$ is expanded as $V_q(c;p)-V_q(c^\circ;p)=\delta_xV_x(p)+\delta_yV_y(p)+\delta_x\delta_yV_{xy}(p)$ with $(\delta_x,\delta_y)=c-c^\circ$ and piecewise affine functions $V_x,V_y,V_{xy}$, which are estimated by their values at $p^\circ$ and their largest variation on the range. For the kernels the same terms are kept as in the first program, but a term is also dropped if the difference of the heights is less than $0.2$ somewhere on the box. For fine nodes in the interior of a base sector that $D$ may meet, the product of lower bounds for the factors of $K_i$ is used. The slope is computed from the values at the centre and the midpoints of the intervals for $\mu'$ and $\mu k'$, and the lengths of the intervals give the bound for the variation. The slopes of all parts are added before the absolute value is taken. If one element is idle and its square is large, the program uses $s=0$ and the maximum over the range instead.

A lower bound that is positive on a box is positive on every part of it. So after a division the program only repeats those of the inequalities (V1) and (V2) that have not yet been proved. The starting boxes are products of two squares with integer corners and side length $1$. There are $210$ such squares that meet the interior of $T\cap[0,20]^2$, and $6\cdot\frac{210\cdot211}2+210^2=177\,030$ starting boxes. A box is divided at the lines of the grid before it is evaluated.

\subsection{Idle elements}

Since $\Phi$ is symmetric, we may assume that $b$ is idle. Let $z=hc$ be its position, $c\in T$, $c_x\ge20$. All eight symmetries $h$ have to be considered, since the two elements play different roles. There are no kernels, and the multipliers of $b$ do not depend on $c$. By Lemma~\ref{lem:dir} it is enough to consider the numbers $R_{ij}$.

\begin{lemma}\label{lem:far}
In the original units, let $z=(x,y)$ with $\max(|x|,|y|)\ge11$. Then at most one of the $20$ shears satisfies $|q(z)|<w_q+\frac1{20}$. For all other shears $V_q(\cdot\,;q(z))=0$.
\end{lemma}

\begin{proof}
By symmetry let $|x|\ge|y|$. The number $w_q+\frac1{20}$ is at most $0.95$ if $|k|\le\frac45$, and it is $1.05$ if $|k|=1$. We say that $q$ is visible if $|q(z)|<w_q+\frac1{20}$. If $|k|\le\frac45$, then $|x+ky|\ge\frac15|x|\ge2.2$, so $x+ky$ is not visible. If $y+kx$ and $y+k'x$ with $k\ne k'$ were both visible, then $2.2\le|k-k'||x|\le1.9$. If $x+y$ or $x-y$ is visible, then $|y|\ge|x|-1.05$ and $|y+kx|\ge|y|-\frac45|x|\ge\frac15|x|-1.05\ge1.15$ for $|k|\le\frac45$, so no $y+kx$ is visible. If both $x+y$ and $x-y$ were visible, then $2|x|<2.1$.
\end{proof}

Accordingly there are three cases.
\begin{enumerate}
\item $20\le c_x\le220$, and $b'$ is active. The positions are divided into boxes as before. Here the program \texttt{vertex} uses the larger one of two lower bounds, the one from the values at the vertices and the one from the maxima of $V_q(z';\cdot)$ over the ranges of $q(z)$. It has $8\cdot595\cdot65=309\,400$ starting boxes, with squares of side length $20$ for $c$. The program \texttt{meanvalue} has $8\cdot210\cdot1525=2\,562\,000$ starting boxes, with squares of side length $4$ for $c$.
\item $c_x\ge220$, and $b'$ is active. By Lemma~\ref{lem:far} at most one term of the sum in $M(b',b)$ is not zero. For each $h$ the programs determine the shears that can be visible, and they use the bound $\sup_pV_q(b';p)\,|q(t)|$ for each of them. Only the position of $b'$ is divided.
\item Both elements are idle. Then $M(b,b')$ depends on the position only through $z'$, and $M(b',b)$ only through $z$. For each $h$ and each pair of base nodes $a,a'$ the programs compute an upper bound for $\sum_qV_q(D_{a'};q(hc))\,|q(D_a)|$ over all idle positions $c\in T$, where $V_q(D_{a'};\cdot)$ belongs to an idle element with the tangent $D_{a'}$. For this the positions $c$ with $20\le c_x\le220$ are divided into squares, and Lemma~\ref{lem:far} is used for $c_x\ge220$. Then there is one inequality for each $h$ and each pair of fine nodes.
\end{enumerate}

\section{The computation}\label{sec:comp}

The programs belong to the archive~\cite{data}. The four parts of the check are as follows.
\begin{enumerate}
\item \texttt{check\_certificate.py} checks with rational numbers that the nodes, sectors, thresholds, shears and symmetries in the certificate are those of Sections~\ref{sec:cert} and~\ref{sec:dir}, that all multipliers are nonnegative multiples of $2^{-30}$, and that the stated bounds for $V_q$ and $S$ hold.
\item \texttt{tables.py} computes the three tables $Q_{ij}$ and the numbers $\gamma_i$. All quantities except the lengths of vectors and the cosines $\zeta_i$ are rational and are computed exactly. For the others the ball arithmetic of Arb~\cite{Arb} with $200$ bits is used. The program also checks $\beta_*<0$ and $\Nb>0$ at the base nodes. It confirms that the values in the certificate are correct lower bounds for $Q_{ij}$ and upper bounds for $\gamma_i$.
\item \texttt{vertex/pairs.cpp} and \texttt{vertex/idle.cpp} check all boxes with the tables from step 2.
\item \texttt{meanvalue/verify.cpp} checks all boxes with the tables in the certificate.
\end{enumerate}
Steps 1, 2 and 3 are sufficient for the proof, and so are steps 1, 2 and 4. The programs in steps 3 and 4 were written in separate sessions of the same AI model (Section~\ref{sec:ai}) and share no code. They use double precision. A lower bound is accepted only if the computed value is larger than $10^{-7}$. The rounding errors are less than $4\cdot10^{-8}$ (Appendix~\ref{app:round}). So Lemma~\ref{lem:dir} can be applied with $\delta=6\cdot10^{-8}$, and this gives Proposition~\ref{prop:comp}. If a box is divided, all its parts are processed. As an additional test, the programs add the volumes of the accepted and the discarded parts of every starting box and compare the sum with the volume of the starting box. The numbers always agreed exactly.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llrrr@{}}
\toprule
program & elements & starting boxes & evaluations & accepted boxes \\ \midrule
\texttt{vertex} & active, active & 1\,417\,885 & 208\,328\,297 & 104\,326\,841 \\
& idle ($c_x\le220$), active & 309\,400 & 5\,363\,494 & 2\,806\,044 \\
& idle ($c_x\ge220$), active & 33\,320 & 33\,494 & 33\,407 \\ \midrule
\texttt{meanvalue} & active, active & 177\,030 & 239\,910\,508 & 129\,967\,940 \\
& idle ($c_x\le220$), active & 2\,562\,000 & 17\,912\,463 & 12\,987\,258 \\
& idle ($c_x\ge220$), active; idle, idle & 1\,680 & 110\,222 & 6\,333 \\ \bottomrule
\end{tabular}
\caption{The final run. No box failed. For \texttt{meanvalue} the evaluations in which only a part of the inequalities had to be checked are included; the last row also contains the squares for two idle elements. In the third row there is one starting box for each cell for $z'$, each $h$ and each choice of at most one visible shear.}
\label{tab:run}
\end{table}

Table~\ref{tab:run} shows the size of the computation. On a personal computer with an Intel Core i5-13400, \texttt{vertex} took about $45$ minutes and \texttt{meanvalue} about $16$ minutes with five processes, while other programs were running. For two idle elements the smallest lower bound was $0.0168$ in \texttt{vertex} and $0.0197$ in \texttt{meanvalue}, which uses smaller squares.

\paragraph{Tests.} The following tests are not part of the proof. They were made in floating-point arithmetic in order to find errors.
\begin{itemize}
\item $\Phi$ was computed directly from the definitions \eqref{eq:P}, \eqref{eq:M} and \eqref{eq:PhiM} by two further programs, without boxes and without the reduction of Section~\ref{sec:dir}. A random search with local descent, started from various special configurations, evaluated $\Phi$ about $5.4\cdot10^8$ times. The smallest value was $0.0058$.
\item The two sides of Proposition~\ref{prop:star} and of \eqref{eq:averaged} were computed for random families of two to eight segments and then moved towards equality by a local search. The quotient of the two sides never exceeded $1$. In Proposition~\ref{prop:star} equality is possible.
\item For ten families of segments that are barriers, among them the shortest known barrier, $\Psi(\nu)$ and $\iint\Phi\,d\nu\,d\nu$ were computed with $m=|F|$. All these numbers were negative (they must not be positive), and all covering integrals were at least $1$.
\item A sample of $156\,000$ lower bounds claimed by \texttt{vertex} for $19\,500$ accepted boxes was compared with directly computed values near the vertices and at random points of the boxes. The points were moved inwards by $10^{-7}$ of the side length, because the kernels are discontinuous. No claimed bound exceeded a computed value by more than $3\cdot10^{-8}$, which is explained by this shift. The same was done for \texttt{meanvalue}, where only the smallest bound of each box was compared.
\item Altered certificates were rejected, for example the same multipliers with $m=2.11$, multipliers multiplied by $0.97$, and multipliers set to zero at one position. The archive contains a program that repeats such tests.
\end{itemize}

\paragraph{Limits of the method.} Experiments in floating-point arithmetic suggest that the inequality of Proposition~\ref{prop:quad}, even with better multipliers, does not lead to a bound far beyond $2.17$. This is an estimate and not a proved statement.

\section{Relation to earlier work}\label{sec:prior}

Jones~\cite{Jones} proved the bound $2$, half of the perimeter, by integrating the lengths of the projections over all directions. Kawamura, Moriyama, Otachi and Pach~\cite{KMOP} improved it by showing that two parts of a barrier that face each other have overlapping projections in some directions \cite[Lemmas 7 and 8, numbering of the arXiv version]{KMOP}. Kiderlen and Pausinger~\cite{KP} gave a better constant with this method and a stability result of Steinerberger~\cite{St}.

The present work was done after reading Kiderlen's preprint~\cite{Kid}, and it uses several ideas from it: the reduction from arbitrary sets to families with a small deficit (Lemma~\ref{lem:red} and its proof are \cite[Lemma 2]{Kid}, and Corollary~\ref{cor:red} is the paragraph that follows it there), coordinate shears instead of rotations, also in diagonal coordinates, and the counting of pairs that change their order, the packing of projected mass (the formula for $\Jh$ is from \cite[Section 4.1]{Kid}), and covering conditions with piecewise affine test functions \cite[(4)]{Kid}. The comparison of a centre with many leaves also occurs there. In \cite[Appendix B.2]{Kid}, ``A weighted star of comparisons'', one group is packed as a whole and the leaves stay where they are. The weight of a leaf there is $\min(1,D_1/(c+v))$ with $D_1=c+a_0$, where $c$ is the half width of a truncation square and $a_0$ a cutoff for the velocity $v$. This is a constant multiple of our weight $g$ if $c$ and $a_0$ are identified with $c_0$ and $t_0$. Two parts of Lemma~\ref{lem:one} are contained in~\cite{Kid} or follow from it directly. Part (ii) is the bound for the displacement in \cite[Section 4.1]{Kid}. Part (i) follows from the inequality \cite[(5)]{Kid} for forests of comparisons: apply it to the star whose centre is the packed projection of $C$ and whose leaves are the single segments of $R$ at their original places, and integrate over the line.

The following parts were developed in this project, and we have not found them in the two papers~\cite{KMOP,Kid} or in the other literature that we searched: inequality (iii) of Lemma~\ref{lem:one}; Proposition~\ref{prop:star}, in which the amplitudes of the projections are followed exactly while the direction changes; the averaged quadratic inequality of Proposition~\ref{prop:quad}; and Proposition~\ref{prop:cert}, in which the multipliers of the covering conditions depend on a second element, together with the certificate. This does not mean that they do not exist elsewhere. The use of multipliers itself is the usual duality of linear programming.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The method, the proof, the certificate, the programs, the tests and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code on 22 and 23 December 2026. The work was divided among several sessions. A session is a separate conversation with the AI system. It knows the work of the other sessions only from files and from the messages that it receives. One session developed the method and wrote the proof, the certificate and the program \texttt{meanvalue}. A separate session derived all steps of the proof again, wrote the program \texttt{vertex} from the text of the proof and a description of the file format before it looked at \texttt{meanvalue}, computed the tables $Q_{ij}$ and $\gamma_i$ again, and tried to refute the result with the tests of Section~\ref{sec:comp}. It found no error in the result. It found gaps in the explanation, inaccurate statements about earlier work and weaknesses of the program \texttt{meanvalue}, for example a missing check of the input; all of them are corrected here. A third session coordinated the work, wrote this text, prepared the programs for publication and ran the final versions on the whole certificate. A fourth session, which had not taken part in the earlier work, checked the text and the archive before publication. It first read the paper without the other documents and the programs, and from the paper alone it wrote a program that reads the certificate and computes $\Phi$, $Q_{ij}$, $\gamma_i$ and the conditions (V1) and (V2). Then it compared the published programs with the original ones, repeated a part of the computation, and compared the statements about earlier work with the sources. It found no error in the lemmas and propositions, and all values that it computed agreed. It found that the first version of the estimate of the rounding errors in Appendix~\ref{app:round} was not sufficient, and it found false or misleading sentences in the text, for example about the origin of Lemma~\ref{lem:one}(i) and in the definition of $\zeta_i$. They are corrected here. After version~1 had been published, a fifth session checked only Appendix~\ref{app:round}. It derived bounds for the rounding errors from the programs before it read the appendix, and it computed the lower bounds of a sample of the accepted boxes again with higher precision. It confirmed the bounds $4\cdot10^{-8}$ and $10^{-9}$ for the rounding errors, but it found mistakes in the argument for the first of them, a wrong number in the argument for the second, and gaps in the explanation, which are corrected in version~2. Before version~2 was published, a sixth session checked the new explanation in Appendix~\ref{app:round} sentence by sentence. It proved every statement again or recomputed the numbers with exact or $128$-bit arithmetic, and it searched for boxes that contradict single statements. It confirmed all bounds. One statement was false without an additional condition, and some numbers did not follow from the stated reasons. These places are corrected.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI, chose this problem from several candidates proposed by the AI system, started the research session on a personal computer, had the coordinating AI session set up the sessions for the verification and for the final check (the instructions for all sessions were drafted by the AI system), required that a result be verified by a separate session before publication, and decided to publish it. After version~1 had been published, the author decided to have Appendix~\ref{app:round} checked by a further session, which led to version~2, and to have the new explanation checked again before version~2 was published.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematical argument personally. The claim that the theorem is correct rests on the written proof and on the programs, which anyone can read and run. The proof and its verification were produced by the same AI model, so errors that this model tends to overlook could have remained undetected. No mathematician has reviewed the paper so far. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.

\appendix

\section{Format of the certificate}\label{app:format}

The file \texttt{certificate.bin} has $219\,126\,944$ bytes. Integers have $32$ bits, all other numbers are double precision numbers, and everything is little-endian without padding. Lengths are in units of $\frac1{20}$, and all numberings start with $0$. The file contains, in this order:
\begin{enumerate}
\item eight integers: $20261222$, then the numbers of base nodes ($36$), fine nodes ($92$), base sectors ($28$), fine sectors ($84$), shears ($20$), knots ($620$) and coordinates of the grid ($35$);
\item the number $m$ and the $35$ coordinates of the grid;
\item for each base node the two coordinates of the vector $D_a$ and four integers, the \emph{flags}. The flag for $i=1,\dots,4$ is $1$ if $|t_u|\ge\tau_0|t_v|$ in the adjacent sector and $0$ otherwise. For a double node this is the sector to which the node belongs; for a single node both adjacent sectors have the same flags;
\item for each base sector the numbers of its two base nodes;
\item for each fine node two integers $a,a'$, the number $\beta$, the two coordinates of $d=(1-\beta)D_a+\beta D_{a'}$, and four flags. For base nodes $a=a'$ and $\beta=0$. In the last base sector, from the direction $(-5,1)$ to the direction $(-1,0)$, the second node has the vector $D_{a'}=(1,0)$, which is replaced by $(-1,0)$;
\item for each fine sector the numbers of its two fine nodes and of its base sector;
\item for each shear three integers: $0$ for $x+\frac j5y$ or $1$ for $y+\frac j5x$, then $j$, then $20+4|j|$;
\item the $92$ numbers $\gamma_i$, then the three tables $Q_{ij}$ of size $92\times92$ (row $i$, column $j$) for two active elements, for $b$ idle and $b'$ active, and for two idle elements;
\item for each of the eight symmetries $h=0,\dots,7$ the $36$ numbers of the nodes to which the base nodes are mapped. The symmetry $h$ exchanges $x$ and $y$ if $h$ is odd, then changes the sign of $x$ if the binary digit $2$ of $h$ is set, and then changes the sign of $y$ if the binary digit $4$ is set;
\item the multipliers: for each position node, for each base node, the values of $V_q$ at the $620$ knots. The knots are ordered by the shears in the order of item 7 and, for each shear, from left to right. The values are densities in the original units, as in Section~\ref{sec:cert}. So $S(b)$ is $\frac1{20}$ times the sum of the values, where the values at the two end points of each window count one half. The position node with the grid coordinates number $i_x$ and $i_y$ has the number $35i_x+i_y$, and the last node, $1225$, is the one for idle elements.
\end{enumerate}
Position nodes with $i_y>i_x$ are only needed for the cells on the diagonal. The file is distributed as \texttt{certificate.bin.xz}, divided into parts.

The file \texttt{tables.bin} written by \texttt{tables.py} contains the integers $92$ and $0$, the number $m$, the numbers $\gamma_i$ and the three tables $Q_{ij}$.

\section{Rounding errors}\label{app:round}

Let $\mathsf u=2^{-53}$. The programs in steps 3 and 4 use IEEE double precision with rounding to nearest. They must be compiled without options that allow the compiler to change the order of operations, and without automatic contraction to fused operations. When they read the input, both programs check that its values lie in the ranges given below.

\paragraph{The program \texttt{vertex}.} It checks $V_q\le1.97$, $S\le21.06$, $|D_a|\le1.61$, $|q(D_a)|\le2.25$, $0\le\gamma_i\le1.4\cdot10^{-3}$ and $|Q_{ij}|\le1.51$ for all entries.
\begin{enumerate}
\item \emph{Coordinates.} For two active elements the sides of the boxes are at least $2^{-16}$. So all coordinates, their differences and the values of $u$ and $v$ in the four coordinate systems are multiples of $2^{-16}$ and are computed exactly. For an idle element the sides for $c$ have the lengths $20\cdot2^{-n}\ge20\cdot2^{-21}$, and the coordinates are multiples of $2^{-19}$, which are also exact. The signs of the differences of $u$ and $v$ are exact, and so are the bilinear weights.
\item \emph{Multipliers.} The value of a shear at a position has an error of at most $2.5\cdot10^{-14}$ for active and $2\cdot10^{-13}$ for idle positions. The functions $V_q$ are continuous, and their slopes are at most $1.97$, so the error of $V_q$ is less than $5\cdot10^{-13}$. A value of $M$ is a sum of $21$ products, the sum of the absolute values is less than $106$, and the total error is less than $3\cdot10^{-11}$. The error terms of Lemma~\ref{lem:kink} contain the numbers $n-q^-$ and $q^+-n$, whose errors have the same size as those of the values of the shears. A knot that is included or left out because of a rounding error does not change the sum by more than such an error does. With the values of the certificate the error of the sum of these terms is less than $3\cdot10^{-11}$ for two active elements and less than $2\cdot10^{-10}$ for an idle and an active element.
\item \emph{Kernels at the vertices.} Only times with $|k|<1$ matter. The factors $w$, $\psi$, $g$ have relative or absolute errors of at most $10\,\mathsf u$, the amplitudes are at most $4$, and the total error is less than $10^{-12}$.
\item \emph{Decisions.} The heights are compared with $\pm c_0$, which is $\pm13$ or $\pm20.4$, with $\pm s_0$, which is $\pm2$ or $\pm2.8$, and with $\pm t_0$, which is $\pm6$ or $\pm10$. These integers are exact, and the distance between $20.4$ or $2.8$ and a multiple of $2^{-16}$ is at least $3\cdot10^{-6}$, so these comparisons are always correct. The extreme values of $k$ on the box are quotients of two exact numbers. Such a quotient is equal to $\pm k_1$ or $\pm k_2$, or its distance from these numbers is at least $9\cdot10^{-9}$. So the comparisons with $k_1$ and $k_2$, on which the interval for $w'$ depends, are correct too. If the starting rule or the sign of an amplitude is decided wrongly because of a rounding error, the amplitude is less than $10^{-15}$.
\item \emph{Error terms of the kernels.} These are the critical quantities, because the difference of the heights can be as small as $2^{-16}$, and because the lengths of intervals are computed as differences. We use the notation of Section~\ref{sec:pos}. The intervals for $\mu'$ and $\mu k'$ are sums of products. The factors are intervals for $w$ or $w'$, for the difference of the two values of $\psi$ or for $\psi'$, for $g$, that is, for the bracket in \eqref{eq:K}, or for $g'$, and for $k'$. We compare the errors of the end points of an interval with the largest absolute value in this interval. For the difference of the values of $\psi$ these errors are less than two parts in $10^{10}$: for $i=1,2$ the difference is exact, and for $i=3,4$ the values of $\psi$ have errors of less than $1.5\,\mathsf u$, and the largest value of the difference on the box is $0$ or at least $2\cdot10^{-6}$, because the heights are multiples of $2^{-16}$ and $2.8\cdot2^{16}=183500.8$. For the other factors they are at most $10\,\mathsf u$ times the largest absolute value, except for $w$, which has an absolute error of at most $8\,\mathsf u$.

Digits can be lost when the lengths of the intervals are computed. A coordinate system is used only if $|k|<k_2$ somewhere on the box, since otherwise $w=0$ on the whole box. For each coordinate system that is used there are three cases.
\begin{enumerate}[label=(\alph*)]
\item $|k|>1$ somewhere on the box. Then $w=0$ and $w'=0$ there, so the intervals for $w$ and for $w'$ contain $0$. Every product has one of these two factors. So its interval contains $0$ too, and it is at least as long as its largest absolute value.
\item $|k|\le1$ on the whole box, and the largest absolute value of the difference of the heights is at least twice the smallest one. Then the interval for the reciprocal of this difference is at least half as long as its largest absolute value. The same is true for $k'$ and for every product with the factor $k'$, because a product of two intervals is at least as long as one factor times the largest absolute value of the other one. The products without the factor $k'$ are less than $1$, and the error that comes from them is less than $10^{-13}$.
\item $|k|\le1$ on the whole box, and the largest absolute value of the difference of the heights is less than twice the smallest one. Then the products of the side lengths with the bounds for $|k'|$ have the sum $3$ at most, and the error of the subtracted terms is less than $10^{-12}$.
\end{enumerate}
In the cases (a) and (b) the errors of the end points change the subtracted terms by at most four times their relative size. The interval for $k$ is not short. In the case (a) its length is at least $1-k_2$. In the case (b) it is at least half of the largest value of $|k|$ for $i=1,2$ and at least $\frac1{10}$ for $i=3,4$. For the last bound let $p=|x-x'|$ and $q=|y-y'|$ for the positions $z=(x,y)$ and $z'=(x',y')$. Since $|k|\le1$, the difference of the heights is $\pm(p+q)$ and $k=\pm(p-q)/(p+q)$. Since $p+q$ changes by a factor of at least $2$ on the box, so does $p/q$, and since $|k|<k_2$ somewhere on the box, $k$ changes by more than $\frac1{10}$. The number $|\Lambda_i|$ is at least half of the length of the interval for $k$ times $|t_{v,i}|$. Therefore the errors of this length and of the numbers $|\Lambda_i|$ are less than one part in $10^{13}$. The error of $w$ only matters if $|k|>k_1$ somewhere on the box. Then it is compared with the products that contain $w'=\pm1/(k_2-k_1)$. For the products of $w$ with the difference of the values of $\psi$ it corresponds to less than one part in $10^{13}$. For the product of $w$, $\psi'$ and $g$ in the case (a) it corresponds to less than one part in $10^{10}$ if the difference of the heights is less than $1$ in absolute value somewhere on the box; otherwise $|k|\le7$ on the box, because its sides are at most $1$ and $|k|<k_2$ somewhere on it, and the error is less than $10^{-12}$. On an accepted box the computed lower bound is positive, and the values of $R_{ij}+K_{ij}$ at the vertices are less than $22$, so the subtracted terms are less than $22$. So their error is less than $22\cdot(4\cdot2\cdot10^{-10}+10^{-10}+10^{-12})+10^{-11}<2\cdot10^{-8}$.
\item \emph{Interpolation to fine nodes and sums.} The weights are multiples of $\frac14$ and exact. The error is less than $10^{-13}$.
\item \emph{Inequality} (V2). The weights $w_1,w_2$ have errors of less than $10^{-13}$. For the decision whether $D$ can lie in a sector a tolerance of $10^{-9}$ is added on the safe side.
\end{enumerate}
Altogether the error is less than $4\cdot10^{-8}$. For idle elements there are no kernels, and the maxima of $V_q$ over the ranges of $q(z)$ have errors of the same size as the values of $V_q$. So the error is much smaller.

\paragraph{The program \texttt{meanvalue}.} It checks $V_q\le8$, $S\le64$, $|D_a|\le2.2$ and $|Q_{ij}|<64$. From step 1 we know the better bounds $V_q\le1.97$, $S\le21.05$, and the node vectors.
\begin{enumerate}
\item Half of the side length of a box is at least $2^{-12}$. The centres of the boxes are multiples of $2^{-12}$, and they are exact. The centre and the ends of the range of $p$ are computed with errors of less than $10^{-13}$, also for idle elements, whose coordinates are at most $220$ here. The slopes of $V_q$ are at most $1.97$. From these positions the values of $V_q$ and the linear bounds are computed with at most $50$ operations with numbers of size at most $4$, so their errors are less than $10^{-12}$. The number $\rho$ is computed for the slope $s$ that is actually used, so an error of $s$ does not matter.
\item A knot is skipped if its distance to the centre $p^\circ$ of the range is less than $10^{-10}$. Since $5p^\circ$ is a multiple of $2^{-12}$, the distance is then exactly $0$, and the linear bound holds there because $\rho\ge0$.
\item A value of $M$ is a sum of $21$ products. Its error and the errors of the slopes and variations of the multipliers, multiplied by the half side lengths, are together less than $10^{-10}$. The interpolation to the fine nodes and the weights in (V2) are treated as in items 6 and 7 for \texttt{vertex}.
\item A kernel is used only if the difference of the heights is at least $0.2$ on the whole box. If $|k|\le1$ on the whole box, all intermediate values are less than $10^3$, and the error is less than $10^{-10}$. Otherwise the intervals for the derivatives of the kernel contain $0$, as in case (a) of item 5 for \texttt{vertex}. So the slope of the kernel at the centre is at most as large as the bound for its variation. Therefore no digits are lost, although the slopes of the multipliers and of the kernels are added before the absolute value is taken, and the terms that are subtracted for the variation of the kernels are less than $22$ where they are used on an accepted box. The heights are multiples of $2^{-12}$ here, so the difference of the values of $\psi$ is $0$ or at least $3\cdot10^{-5}$, and the error is less than $7\cdot10^{-10}$.
\item The decisions are correct or harmless for the same reasons as in items 4 and 7 for \texttt{vertex}.
\end{enumerate}
Altogether the error is less than $10^{-9}$.

\end{document}